\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The largest permutation groups with no transposition and no 3-cycle: a proof of Holt's conjecture in every degree at least 14},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Alt}{\mathrm{Alt}}
\newcommand{\md}{\mathrm{md}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\AGL}{\mathrm{AGL}}
\newcommand{\cB}{\mathcal{B}}

\title{The largest permutation groups with no transposition and no 3-cycle:\\ a proof of Holt's conjecture in every degree at least 14}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $f(n)$ be the largest order of a subgroup of the symmetric group $S_n$ that contains no transposition and no $3$-cycle. We prove that $f(n)=2^{\lfloor n/2\rfloor-1}\lfloor n/2\rfloor!$ for every $n\ge14$, as Holt guessed in 2013 for large $n$; the formula fails for $n=13$. For even $n=2m\ge14$ the subgroups of this order with no transposition and no $3$-cycle form exactly two conjugacy classes, both of index $2$ in the wreath product $S_2\wr S_m$; for odd $n\ge15$ they are these groups with one fixed point. The tool is a bound $|X|\,|Y|\le\sqrt{8(n+1)/5}\;n!$, for every $n\ge13$, on pairs of subgroups $X,Y$ of $S_n$ that have a common subgroup $K$ with no transposition and no $3$-cycle containing every commutator $xyx^{-1}y^{-1}$ with $x\in X$, $y\in Y$. The proof is computer-assisted: it uses the list of primitive groups of degree at most $60$ in the GAP library and exact machine checks of finitely many inequalities.
\end{abstract}

\noindent{\small\emph{This note is a preprint. Its results may later be combined into a longer paper on permutation groups of large minimal degree.}}

\section{Introduction}

For a subgroup $G$ of the symmetric group $\Sym(\Omega)$ on a finite set $\Omega$, the \emph{minimal degree} $\md(G)$ is the least number of points moved by a non-identity element of $G$, with $\md(1)=\infty$. A permutation that moves exactly two points is a transposition and one that moves exactly three points is a $3$-cycle, so $\md(G)\ge4$ if and only if $G$ contains no transposition and no $3$-cycle. Write $S_n=\Sym(\{1,\dots,n\})$ and $A_n$ for its alternating subgroup, and let
\[
f(n)=\max\{\,|G| : G\le S_n,\ \md(G)\ge4\,\}\quad(n\ge1),\qquad g(n)=2^{\lfloor n/2\rfloor-1}\,\lfloor n/2\rfloor!\quad(n\ge2).
\]
For $n\ge2$, if only transpositions are excluded, the largest group is $A_n$, of order $n!/2$. This note determines the largest order when $3$-cycles are excluded as well, in every degree $n\ge14$.

The question was asked on MathOverflow in January 2013~\cite{MO}. In his answer there, Holt considered, for even $n=2m$, the stabilizer $W_m\cong S_2\wr S_m$ in $S_{2m}$ of the partition of $\{1,\dots,2m\}$ into the pairs $\{2i-1,2i\}$, and observed that $W_m$ has a subgroup of order $2^{m-1}m!$ with no transposition and no $3$-cycle: the semidirect product of the group of even permutations that map every pair to itself with a complement $S_m$. With the complement chosen as below, this is the group $H_m=W_m\cap A_{2m}$. So $f(n)\ge g(n)$ for every $n\ge2$ (for odd $n$, fix a point). He wrote: ``I would guess that this is the best you can do for large $n$'', and pointed to the bound $4^n$ of Praeger and Saxl for primitive groups. We call this guess Holt's conjecture. The On-Line Encyclopedia of Integer Sequences records $f(n)$ for $n\le13$ as sequence A208232~\cite{OEIS}: $1,1,1,4,20,120,168,1344,1512,1920,7920,95040,95040$. By these values $f(n)>g(n)$ for $n\in\{5,\dots,9,11,12,13\}$ and $f(n)=g(n)$ for $n\in\{2,3,4,10\}$.

To state the result we need a second subgroup of $W_m$. Let $B_m\cong C_2^m$ be the subgroup generated by the transpositions $t_i=(2i-1\ \,2i)$, $1\le i\le m$, and for $\pi\in S_m$ let $\hat\pi\in S_{2m}$ be the permutation $2i-1\mapsto2\pi(i)-1$, $2i\mapsto2\pi(i)$. Every element of $W_m$ is $\beta\hat\pi$ for a unique $\beta\in B_m$ and a unique $\pi\in S_m$; write $|\beta|$ for the number of pairs that $\beta$ exchanges. Then
\[
H_m=\{\beta\hat\pi : |\beta|\ \text{even}\},\qquad K_m=\{\beta\hat\pi : (-1)^{|\beta|}=\sgn\pi\},
\]
and both are subgroups of index $2$ in $W_m$ (Lemma~\ref{lem:HK}). For example, $W_2$ is a dihedral group of order $8$, $H_2=\{1,(1\,2)(3\,4),(1\,3)(2\,4),(1\,4)(2\,3)\}$ is the Klein four-group, and $K_2=\langle(1\,3\,2\,4)\rangle$ is cyclic of order $4$.

\begin{theorem}\label{thm:main}
\begin{enumerate}[(a)]
\item For every $n\ge14$, $f(n)=g(n)=2^{\lfloor n/2\rfloor-1}\lfloor n/2\rfloor!$.
\item For every even $n=2m\ge14$, the subgroups of $S_n$ of minimal degree at least $4$ and order $g(n)$ form exactly two conjugacy classes, the class of $H_m$ and the class of $K_m$.
\item For every odd $n=2m+1\ge15$, the subgroups of $S_n$ of minimal degree at least $4$ and order $g(n)$ form exactly two conjugacy classes, the classes of $H_m$ and of $K_m$ regarded as subgroups of $S_n$ that fix the point $n$.
\end{enumerate}
\end{theorem}

\paragraph{Scope.} Theorem~\ref{thm:main} is an exact statement for every degree $n\ge14$ and for all subgroups of $S_n$, transitive or not. It does not extend to $n=13$: the Mathieu group $M_{12}$ with a fixed point gives $f(13)\ge95040>23040=g(13)$. Parts (b) and (c) classify only the groups of order $g(n)$. For $d\ge5$ the largest order of a subgroup of $S_n$ of minimal degree at least $d$ is not determined here; it is at most $f(n)$. The proof relies on the GAP library of primitive groups of degree at most $60$ and on exact machine checks of finitely many inequalities (see `Computations').

\medskip
The upper bound rests on a statement about pairs of subgroups. A \emph{triple} on a finite set $\Omega$ is a triple $(K,X,Y)$ of subgroups of $\Sym(\Omega)$ such that
\begin{equation}\label{eq:triple}
K\le X\cap Y,\qquad \md(K)\ge4,\qquad xyx^{-1}y^{-1}\in K\ \text{ for all }x\in X,\ y\in Y.
\end{equation}
Then $X$ and $Y$ normalize $K$ (Lemma~\ref{lem:basic}), and \eqref{eq:triple} says that the images of $X$ and $Y$ in $N_{\Sym(\Omega)}(K)/K$ commute elementwise. For every subgroup $N$ with $\md(N)\ge4$, both $(N,N,N)$ and $(N,N,N_{\Sym(\Omega)}(N))$ are triples. For example, $(V,A_4,A_4)$ is a triple on four points, where $V$ is the Klein four-group, because the commutator subgroup of $A_4$ is $V$. Define $\psi(n)$ for integers $n\ge1$ by
\begin{equation}\label{eq:psi}
\begin{array}{c|cccccccccc}
n & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 12\\ \hline
\psi(n) & 1 & 2 & \frac32 & 6 & \frac{10}{3} & 20 & \frac{28}{5} & \frac{224}{5} & \frac{63}{10} & \frac{132}{7}
\end{array}
\qquad
\begin{array}{l}
\psi(n)=\sqrt{\tfrac{8(n+1)}{5}}\\[2pt]
\text{for } n\in\{10,11\}\text{ and } n\ge13 .
\end{array}
\end{equation}
Each value in the table is attained by some triple (Remark~\ref{rem:sharp}); the constant $\frac85$ is the bound $u_b<\frac85$ of Lemma~\ref{lem:wallis} for central binomial coefficients, which enter through imprimitive groups with blocks of size $2$.

\begin{theorem}\label{thm:triple}
For every $n\ge1$ and every triple $(K,X,Y)$ on a set of $n$ points, $|X|\,|Y|\le\psi(n)\,n!$.
\end{theorem}

\begin{corollary}\label{cor:norm}
Let $n\ge1$ and let $N\le S_n$ have minimal degree at least $4$.
\begin{enumerate}[(a)]
\item $|N|\cdot|N_{S_n}(N)|\le\psi(n)\,n!$; in particular $|N|^2\le\psi(n)\,n!$, so $f(n)^2\le\psi(n)\,n!$.
\item $|N|\cdot|N_{S_n}(N)|\le\frac{56\sqrt2}{5}\,\sqrt n\;n!$ (note $\frac{56\sqrt2}{5}=\psi(8)/\sqrt8$), with equality if and only if $n=8$ and $N$ is conjugate to the affine group $\AGL(3,2)$ of order $1344$, which is its own normalizer in $S_8$.
\item For every even $n=2m\ge2$, $|H_m|\cdot|N_{S_n}(H_m)|\ge\sqrt{(n+1)/3}\;n!$. Hence for every even $n\ge14$ the largest value of $|N|\cdot|N_{S_n}(N)|/n!$, over the subgroups $N\le S_n$ of minimal degree at least $4$, lies between $\sqrt{(n+1)/3}$ and $\sqrt{8(n+1)/5}$.
\end{enumerate}
\end{corollary}

\paragraph{Idea of the proof.} A primitive group of minimal degree at least $4$ does not contain $A_n$, so it is small. In Theorem~\ref{thm:triple} the group $W=\langle X,Y\rangle$ need not have minimal degree at least $4$; when $W$ is primitive, either $K=1$ and $X$ and $Y$ commute elementwise, or $W$ does not contain $A_n$. Every other group preserves a partition, into two invariant sets or into blocks, and the elements that fix every part form a subgroup of a direct product of symmetric groups that still has minimal degree at least $4$. The condition \eqref{eq:triple} is inherited when a triple is cut along an invariant set, and $|X|\,|Y|$ is exactly multiplicative under the cut (Lemma~\ref{lem:split}); together with the bound for primitive groups (Lemma~\ref{lem:prim}) and the inequalities of Lemma~\ref{lem:ineq}, this proves Theorem~\ref{thm:triple} by induction on $n$. Theorem~\ref{thm:triple} applied to $(D,D,D)$ for the kernel $D$ of a block system with $b$ blocks of size $a$ gives $|D|^2\le(\psi(a)\,a!)^b$. For an intransitive group, the group induced on one invariant part normalizes, but need not equal, the group induced there by the pointwise stabilizer of the other part; this is why the normalizer form, Corollary~\ref{cor:norm}(a), is needed, and it gives Proposition~\ref{prop:split}. For $n\ge14$ the resulting bounds on $|G|^2$ are below $g(n)^2$ when the blocks have size $a\ge3$ and when an intransitive group fixes no point; when the blocks have size $2$, a parity count gives $|G|\le g(n)$. Lemma~\ref{lem:small} starts the induction, Lemma~\ref{lem:num} collects the comparisons with $g(n)$, and Lemma~\ref{lem:HK} gives the lower bound and the two classes.

\paragraph{Credit and priority.} The group $H_m$ is the zero-sum subgroup of $C_2\wr S_m$ in Bailey~\cite[Sect.~3.3]{Bai06}, where its minimal degree is computed. Holt~\cite{MO} gave it as the lower bound $f(2m)\ge2^{m-1}m!$ and made the conjecture. The division into intransitive, imprimitive and primitive groups was proposed by Pasechnik~\cite{MO}. The groups $H_m$ and $K_m$ are $G_1$ and $G_2$ in Anderson, Bertelli and O'Dorney~\cite[Thm.~3.4]{ABO}, who determine the maximal subgroups of $S_2\wr S_m$ that project onto $S_m$, and in Hokken and Koukoulopoulos~\cite[Sect.~14]{HK}, who note that they are not permutation isomorphic. For $n\ge5$, Brewster and Wilcox~\cite{BW} show that the largest value of $|X|\,|C_{S_n}(X)|$ is $n!$, which is stronger than the case $K=1$ of Theorem~\ref{thm:triple}. Holt~\cite[Sect.~3]{Hol10} observes that his lists of the conjugacy classes of subgroups of $S_n$ answer the question of the largest subgroup of given minimal degree for $n\le18$, and lists $\AGL(3,2)$ as the largest subgroup of $S_8$ of minimal degree at least $4$. To our knowledge, the bound $f(n)\le g(n)$ for every $n\ge14$, parts (b) and (c) of Theorem~\ref{thm:main}, Theorem~\ref{thm:triple} and Corollary~\ref{cor:norm}(b) have not been stated before.

\section{Preliminaries}\label{sec:prelim}

Permutations act on the left. For $g\in\Sym(\Omega)$, $\supp(g)$ is the set of points moved by $g$. For $G\le\Sym(\Omega)$ and a $G$-invariant set $\Delta\subseteq\Omega$, $G^\Delta\le\Sym(\Delta)$ is the group of restrictions of the elements of $G$ to $\Delta$, and $G_{(\Delta)}$ is the pointwise stabilizer of $\Delta$ in $G$; the restriction map $G\to G^\Delta$ has kernel $G_{(\Delta)}$, so $|G|=|G^\Delta|\cdot|G_{(\Delta)}|$. A transitive group $G\le\Sym(\Omega)$ is \emph{primitive} if it preserves no partition of $\Omega$ other than the two trivial ones; a \emph{block system} of a transitive group is an invariant partition into parts (blocks) of equal size $a$ with $1<a<|\Omega|$. A group is \emph{semiregular} if no non-identity element fixes a point.

\begin{lemma}[cited facts]\label{lem:facts}
Let $G\le\Sym(\Omega)$ with $|\Omega|=n$.
\begin{enumerate}[(a)]
\item {\rm\cite[Theorem~1.6A(v)]{DM}} If $G$ is primitive and $1\ne H\trianglelefteq G$, then $H$ is transitive.
\item {\rm\cite[Theorem~4.2A(i)]{DM}} If $G$ is transitive, then its centralizer in $\Sym(\Omega)$ is semiregular, so it has order at most $n$.
\item {\rm\cite[Corollary~3.3A]{DM}} $\Alt(\Omega)$ is simple for $n\ge5$.
\item {\rm\cite[Theorem~3.3A]{DM}} If $G$ is primitive and contains a $3$-cycle, then $G\ge\Alt(\Omega)$; if $G$ is primitive and contains a transposition, then $G=\Sym(\Omega)$.
\end{enumerate}
\end{lemma}

We also use that for $n\ge4$ the centralizer of $\Alt(\Omega)$ in $\Sym(\Omega)$ is trivial: if $c$ centralizes $\Alt(\Omega)$ and $c(i)=j\ne i$, choose a $3$-cycle $t$ that fixes $i$ and moves $j$ (one exists because $n\ge4$); then $ct(i)=j$ but $tc(i)=t(j)\ne j$.

For $n\ge5$ let $M(n)$ be the largest order of a primitive subgroup of $S_n$ that does not contain $A_n$, with $M(n)=0$ if there is no such subgroup.

\begin{theorem}[{Praeger and Saxl~\cite{PS80}, as stated in \cite[Sect.~5.6, p.~167, and Sect.~5.9]{DM}}]\label{thm:PS}
For every $n\ge5$, $M(n)\le4^n$.
\end{theorem}

Dixon and Mortimer remark~\cite[Sect.~5.9]{DM} that the proof of Praeger and Saxl is very computational and that not all details are spelled out. Theorem~\ref{thm:PS} also follows from the stronger bound of Mar\'oti~\cite[Corollary~1.2]{Mar02}, proved with the classification of finite simple groups: a primitive subgroup of $S_n$ that does not contain $A_n$ has order less than $3^n$.

\begin{lemma}\label{lem:wallis}
For every integer $b\ge1$ put $u_b=\dfrac{1}{2b+1}\Big(4^b\Big/\dbinom{2b}{b}\Big)^{2}$. Then $\frac43\le u_b<\frac85$, with $u_b>\frac43$ for $b\ge2$. Consequently, for every $b\ge1$,
\begin{equation}\label{eq:binom}
\sqrt{\tfrac{4(2b+1)}{3}}\ \le\ \frac{4^b}{\binom{2b}{b}}\ <\ \sqrt{\tfrac{8(2b+1)}{5}}\qquad\text{and}\qquad \binom{2b}{b}\ \ge\ \frac{4^b}{2\sqrt b}.
\end{equation}
\end{lemma}

\begin{proof}
We have $u_1=\frac13\cdot2^2=\frac43$. Since $\binom{2b+2}{b+1}=\frac{2(2b+1)}{b+1}\binom{2b}{b}$,
\[
\frac{u_{b+1}}{u_b}=\Big(\frac{4(b+1)}{2(2b+1)}\Big)^{2}\cdot\frac{2b+1}{2b+3}=\frac{4b^2+8b+4}{4b^2+8b+3}=1+\frac{1}{(2b+1)(2b+3)}.
\]
So $(u_b)$ is strictly increasing, which gives the lower bounds. Using $1+x<e^x$ for $x>0$ and $\sum_{k\ge1}\frac{1}{(2k+1)(2k+3)}=\frac12\sum_{k\ge1}\big(\frac1{2k+1}-\frac1{2k+3}\big)=\frac16$, we get $u_b\le\frac43e^{1/6}$ for every $b\ge1$. Finally $e^{1/6}<\frac65$, because $(6/5)^6=46656/15625>2.98>e$. Hence $u_b<\frac43\cdot\frac65=\frac85$. The first two inequalities of \eqref{eq:binom} are $\frac43\le u_b<\frac85$ rewritten, since $4^b/\binom{2b}{b}=\sqrt{u_b(2b+1)}$. For the last one, $\frac85(2b+1)\le4b$ when $b\ge2$, so $4^b/\binom{2b}{b}<2\sqrt b$ for $b\ge2$, and for $b=1$ both sides equal $2$.
\end{proof}

\begin{lemma}\label{lem:HK}
Let $m\ge1$.
\begin{enumerate}[(a)]
\item The support of every element of $W_m$ is a union of pairs $\{2i-1,2i\}$. So $W_m$ contains no $3$-cycle, and its transpositions are exactly $t_1,\dots,t_m$.
\item $H_m$ and $K_m$ are subgroups of $W_m$ of order $2^{m-1}m!$ and of minimal degree at least $4$, and $H_m=W_m\cap A_{2m}$.
\item If $m\ge2$, then $H_m$ and $K_m$ are not conjugate in $S_{2m}$, and not conjugate in $S_{2m+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $w\in W_m$ move a point $x$ of the pair $P$. Either $w(P)\ne P$, and then $w(P)\cap P=\emptyset$ and both points of $P$ are moved, or $w(P)=P$ and $w$ exchanges the two points of $P$. So $\supp(w)$ is a union of pairs. In particular $|\supp(w)|$ is even, and if $|\supp(w)|=2$ then $w$ exchanges the two points of one pair and fixes every other point, that is, $w=t_i$ for some $i$.

(b) The permutation $\hat\pi$ is even, because every cycle of $\pi$ of length $\ell$ gives two cycles of $\hat\pi$ of length $\ell$; and $\sgn\beta=(-1)^{|\beta|}$ for $\beta\in B_m$. So $\chi_1(\beta\hat\pi)=(-1)^{|\beta|}$ is the restriction of the sign character of $S_{2m}$ to $W_m$, and $H_m=\ker\chi_1=W_m\cap A_{2m}$. The map $\beta\hat\pi\mapsto\pi$ is the homomorphism given by the action of $W_m$ on the $m$ pairs, so $\chi_2(\beta\hat\pi)=(-1)^{|\beta|}\sgn\pi$ is a homomorphism $W_m\to\{\pm1\}$ too, with kernel $K_m$. Both characters take the value $-1$ at $t_1$, so both kernels have index $2$ in $W_m$, and $|W_m|=2^mm!$. No $t_i$ lies in $H_m$ or in $K_m$; by (a), $H_m$ and $K_m$ contain no transposition and no $3$-cycle.

(c) Every conjugate of $H_m$ consists of even permutations. For $m\ge2$ the element $t_1\hat\pi$ with $\pi=(1\ 2)$ lies in $K_m$ and is an odd permutation.
\end{proof}

\section{Triples: proof of Theorem~\ref{thm:triple}}\label{sec:triple}

\begin{lemma}\label{lem:basic}
Let $(K,X,Y)$ be a triple on $\Omega$. Then $X$ and $Y$ normalize $K$. If $N\le\Sym(\Omega)$ has minimal degree at least $4$, then $(N,N,N)$ and $(N,N,N_{\Sym(\Omega)}(N))$ are triples.
\end{lemma}

\begin{proof}
Let $x\in X$ and $k\in K$. Since $k\in Y$, \eqref{eq:triple} gives $xkx^{-1}k^{-1}\in K$, so $xkx^{-1}\in K$. Let $y\in Y$ and $k\in K$. Since $k\in X$, $kyk^{-1}y^{-1}\in K$, so $yk^{-1}y^{-1}\in K$. For the second statement, if $x\in N$ and $y$ normalizes $N$, then $xyx^{-1}y^{-1}=x\,(yx^{-1}y^{-1})\in N$.
\end{proof}

\begin{lemma}[splitting]\label{lem:split}
Let $(K,X,Y)$ be a triple on $\Omega=\Delta\sqcup\Delta'$, where $\Delta$ and $\Delta'$ are nonempty and invariant under $X$ and under $Y$. Then
\[
\big((K_{(\Delta')})^{\Delta},\ X^{\Delta},\ (Y_{(\Delta')})^{\Delta}\big)\qquad\text{and}\qquad\big((K_{(\Delta)})^{\Delta'},\ (X_{(\Delta)})^{\Delta'},\ Y^{\Delta'}\big)
\]
are triples on $\Delta$ and on $\Delta'$, say $(K_1,X_1,Y_1)$ and $(K_2,X_2,Y_2)$, and $|X|\,|Y|=|X_1|\,|Y_1|\cdot|X_2|\,|Y_2|$.
\end{lemma}

\begin{proof}
First triple. An element of $K_{(\Delta')}$ has the same support as its restriction to $\Delta$, so $\md(K_1)\ge4$. Since $K\le X$ and $K\le Y$, we have $K_{(\Delta')}\le X$ and $K_{(\Delta')}\le Y_{(\Delta')}$, so $K_1\le X_1\cap Y_1$. Let $x\in X$ and $y\in Y_{(\Delta')}$. Then $c=xyx^{-1}y^{-1}\in K$, and $c$ fixes every point of $\Delta'$, because $y$ fixes $\Delta'$ pointwise and $x$ maps $\Delta'$ to itself. So $c\in K_{(\Delta')}$, and the commutator of the restrictions of $x$ and $y$ to $\Delta$ is the restriction of $c$, which lies in $K_1$.

Second triple. The supports are again preserved, so $\md(K_2)\ge4$; $K_{(\Delta)}\le X_{(\Delta)}$ and $K_{(\Delta)}\le Y$ give $K_2\le X_2\cap Y_2$. Let $x\in X_{(\Delta)}$ and $y\in Y$. Then $c=xyx^{-1}y^{-1}\in K$ fixes every point of $\Delta$, because $x$ fixes $\Delta$ pointwise and $y$ maps $\Delta$ to itself. So $c\in K_{(\Delta)}$ and its restriction to $\Delta'$ lies in $K_2$.

Orders. The restriction maps $X_{(\Delta)}\to\Sym(\Delta')$ and $Y_{(\Delta')}\to\Sym(\Delta)$ are injective. Hence $|X|=|X^{\Delta}|\cdot|X_{(\Delta)}|=|X_1|\,|X_2|$ and $|Y|=|Y^{\Delta'}|\cdot|Y_{(\Delta')}|=|Y_2|\,|Y_1|$.
\end{proof}

\begin{lemma}[partitions]\label{lem:parts}
Let $(K,X,Y)$ be a triple on $\Omega=\Omega_1\sqcup\dots\sqcup\Omega_r$, $r\ge1$, where every $\Omega_i$ is nonempty and invariant under $X$ and under $Y$. Suppose that for each $i$ every triple $(K',X',Y')$ on a set of $|\Omega_i|$ points satisfies $|X'|\,|Y'|\le c_i$. Then $|X|\,|Y|\le c_1c_2\cdots c_r$.
\end{lemma}

\begin{proof}
Induction on $r$; the case $r=1$ is the hypothesis. For $r\ge2$ apply Lemma~\ref{lem:split} with $\Delta=\Omega_1$. The first triple is a triple on $\Omega_1$, so $|X_1|\,|Y_1|\le c_1$. The second is a triple on $\Omega_2\sqcup\dots\sqcup\Omega_r$ whose groups $X_2$ and $Y_2$ leave every $\Omega_i$ with $i\ge2$ invariant, so $|X_2|\,|Y_2|\le c_2\cdots c_r$ by induction.
\end{proof}

\begin{lemma}[degrees at most $4$]\label{lem:small}
Every triple $(K,X,Y)$ on $n\le4$ points satisfies $|X|\,|Y|\le\psi(n)\,n!$, that is, $|X|\,|Y|\le1,4,9,144$ for $n=1,2,3,4$.
\end{lemma}

\begin{proof}
If $K=1$, then $X$ and $Y$ commute elementwise, so $X\le C(Y)$, the centralizer of $Y$ in $S_n$, and $|X|\,|Y|\le|Y|\cdot|C(Y)|$.

For $n\le3$ every non-identity permutation moves at most $3$ points, so $K=1$. For $n=1$ the bound is $1$ and for $n=2$ it is $2\cdot2=4$. For $n=3$, as $Y$ runs over the subgroups of $S_3$ (the trivial group, a group of order $2$, $A_3$, $S_3$), $|Y|\cdot|C(Y)|$ takes the values $6,4,9,6$.

Let $n=4$. The elements of $S_4$ that move four points are the three double transpositions and the six $4$-cycles, so these are the only non-identity elements of a subgroup of $S_4$ of minimal degree $4$. A subgroup of $S_4$ of minimal degree $4$ that contains a $4$-cycle $c$ equals $\langle c\rangle$: otherwise its order is $8$, $12$ or $24$; a subgroup of order $8$ or $24$ contains a Sylow $2$-subgroup of $S_4$, which contains transpositions, and the only subgroup of order $12$ is $A_4$, which contains no $4$-cycle. So the subgroups of $S_4$ of minimal degree at least $4$ are the trivial group, the three groups generated by a double transposition, the three cyclic groups of order $4$, and the Klein four-group $V$.
\begin{itemize}[label=$\bullet$]
\item $K=1$. If $Y\in\{1,S_4\}$ then $|Y|\cdot|C(Y)|=24$. Otherwise $|Y|\le12$, and $C(Y)\ne S_4$ because the center of $S_4$ is trivial, so $|C(Y)|\le12$ and $|X|\,|Y|\le144$.
\item $K$ of order $2$, or cyclic of order $4$. Then $K$ has three conjugates in $S_4$, so its normalizer has order $8$; since $X$ and $Y$ normalize $K$ (Lemma~\ref{lem:basic}), $|X|,|Y|\le8$ and $|X|\,|Y|\le64$.
\item $K=V$. The images of $X$ and $Y$ in $S_4/V\cong S_3$ commute elementwise, so the product of their orders is at most $9$ by the case $n=3$, and $|X|\,|Y|\le4\cdot4\cdot9=144$.\qedhere
\end{itemize}
\end{proof}

\begin{lemma}[primitive groups]\label{lem:prim}
For every $n\ge5$, $M(n)^2\le\psi(n)\,n!$, with equality exactly for $n\in\{5,6,7,8,9,12\}$. For $n\le60$ the proof is a computation (see `Computations').
\end{lemma}

\begin{proof}
For $5\le n\le60$ the values of $M(n)$ are computed from the library of primitive groups of GAP~\cite{GAP,PrimGrp} and are listed in Appendix~\ref{app:table}; the comparison of $M(n)^4$ with $\psi(n)^2(n!)^2$ is an exact computation with rational numbers (see `Computations'). For example $M(8)=|\AGL(3,2)|=1344$ and $1344^2=\frac{224}{5}\cdot8!$, and $M(12)=|M_{12}|=95040$ and $95040^2=\frac{132}{7}\cdot12!$. For $n\ge61$, Theorem~\ref{thm:PS} gives $M(n)^2\le16^n$, and $16^n<n!$: in $n!/16^n=\prod_{k=1}^{n}(k/16)$ the factors with $k\le15$ have product $15!/16^{15}>2^{-20}$ (as $15!=1307674368000>2^{40}$), the factors with $16\le k\le31$ are at least $1$, and the at least $30$ factors with $k\ge32$ are at least $2$. So $M(n)^2<n!\le\psi(n)\,n!$.
\end{proof}

\begin{lemma}[inequalities for $\psi$]\label{lem:ineq}
Put $c_0=\frac{56\sqrt2}{5}$, so that $c_0^2=\frac{6272}{25}$.
\begin{enumerate}[(i)]
\item For every $n\ge1$, $1\le\psi(n)\le c_0\sqrt n$, with $\psi(n)=c_0\sqrt n$ only for $n=8$; and $\psi(n)\ge\sqrt{8(n+1)/5}$ for every $n\ge5$.
\item For every $s\ge2$ and $1\le k\le s-1$: $\ \psi(k)\,\psi(s-k)\le\binom sk\,\psi(s)$.
\item For all $a,b\ge2$ with $ab\ge5$: $\ (b!)^2\,(a!)^b\,\psi(a)^b\le(ab)!\,\psi(ab)$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:ineq}. Part (ii) is checked by an exact computation for $s\le400$ and proved by hand for $s\ge401$; parts (i) and (iii) are proved by hand.

\begin{proof}[Proof of Theorem~\ref{thm:triple}]
Strong induction on $n$. Lemma~\ref{lem:small} covers $n\le4$. Let $n\ge5$, let $(K,X,Y)$ be a triple on $\Omega$ with $|\Omega|=n$, and put $W=\langle X,Y\rangle$. By Lemma~\ref{lem:basic}, $K\trianglelefteq W$. Exactly one of the following three cases holds.

\emph{$W$ is intransitive.} Let $\Delta$ be an orbit of $W$ and $k=|\Delta|$, so $1\le k\le n-1$. By Lemma~\ref{lem:split} and the induction hypothesis, $|X|\,|Y|\le\psi(k)\,k!\cdot\psi(n-k)\,(n-k)!$, which is at most $\psi(n)\,n!$ by Lemma~\ref{lem:ineq}(ii).

\emph{$W$ is transitive and imprimitive.} Take a block system $\cB$ with $b\ge2$ blocks of size $a\ge2$, $ab=n$, and let $D$ be the kernel of the action of $W$ on $\cB$. Then $(K\cap D,X\cap D,Y\cap D)$ is a triple: $\md(K\cap D)\ge4$ and $K\cap D\le(X\cap D)\cap(Y\cap D)$ because $K\le X\cap Y$, and for $x\in X\cap D$, $y\in Y\cap D$ the commutator $xyx^{-1}y^{-1}$ lies in $K$ and in $D$. Its groups leave every block invariant. By Lemma~\ref{lem:parts} and the induction hypothesis in degree $a<n$, $|X\cap D|\cdot|Y\cap D|\le(\psi(a)\,a!)^b$. Since $X\cap D$ is the kernel of the action of $X$ on the $b$ blocks, $X/(X\cap D)$ embeds in $\Sym(\cB)$ and $|X|\le b!\,|X\cap D|$, and $|Y|\le b!\,|Y\cap D|$ for the same reason. Hence $|X|\,|Y|\le(b!)^2(a!)^b\psi(a)^b\le\psi(n)\,n!$ by Lemma~\ref{lem:ineq}(iii).

\emph{$W$ is primitive.} Suppose first that $K=1$. Then $X$ and $Y$ commute elementwise, so $W=XY$, $|X|\,|Y|=|W|\cdot|X\cap Y|$, and $X\cap Y$ is contained in the center $Z$ of $W$. If $Z=1$ then $|X|\,|Y|=|W|\le n!$. If $Z\ne1$ then $Z$ is transitive by Lemma~\ref{lem:facts}(a), and $W$ centralizes $Z$, so $|W|\le n$ by Lemma~\ref{lem:facts}(b) and $|X|\,|Y|\le n^2\le n!$. In both cases $|X|\,|Y|\le n!\le\psi(n)\,n!$ by Lemma~\ref{lem:ineq}(i).

Suppose now that $K\ne1$. Then $W$ does not contain $\Alt(\Omega)$. Otherwise $K\cap\Alt(\Omega)$ is a normal subgroup of the simple group $\Alt(\Omega)$ (Lemma~\ref{lem:facts}(c)); it is not $\Alt(\Omega)$, which contains $3$-cycles, so it is trivial, $K$ embeds in $\Sym(\Omega)/\Alt(\Omega)$ and $|K|\le2$; then $\Alt(\Omega)$ normalizes, hence centralizes (a group of order at most $2$ has no non-trivial automorphism), the group $K$, and $K=1$ because the centralizer of $\Alt(\Omega)$ is trivial; a contradiction. So $W$ is a primitive group not containing $\Alt(\Omega)$, and $|X|\,|Y|\le|W|^2\le M(n)^2\le\psi(n)\,n!$ by Lemma~\ref{lem:prim}.
\end{proof}

\begin{remark}[sharpness in small degrees]\label{rem:sharp}
Equality holds in Theorem~\ref{thm:triple} for some triple in each degree $n\le9$ and in degree $12$. For $n\le4$ take $(1,1,1)$, $(1,S_2,S_2)$, $(1,A_3,A_3)$ and $(V,A_4,A_4)$; the last is a triple because the commutator subgroup of $A_4$ is $V$. For $n\in\{5,6,7,8,9,12\}$ take $(G,G,G)$ with $G$ a primitive subgroup of $S_n$ of order $M(n)$ not containing $A_n$: by Lemma~\ref{lem:facts}(d), $\md(G)\ge4$, and $|G|^2=\psi(n)\,n!$ by Lemma~\ref{lem:prim}.
\end{remark}

\section{The normalizer bound: proof of Corollary~\ref{cor:norm}}\label{sec:norm}

(a) By Lemma~\ref{lem:basic}, $(N,N,N_{S_n}(N))$ is a triple, so Theorem~\ref{thm:triple} applies; and $N\le N_{S_n}(N)$.

(b) By (a) and Lemma~\ref{lem:ineq}(i), $|N|\cdot|N_{S_n}(N)|\le\psi(n)\,n!\le c_0\sqrt n\;n!$, and the second inequality is strict unless $n=8$. For $n=8$, equality means $|N|\cdot|N_{S_8}(N)|=\frac{224}{5}\cdot8!=1344^2$. A computation over all $296$ conjugacy classes of subgroups of $S_8$ (see `Computations') finds that $128$ of them consist of groups of minimal degree at least $4$ and that exactly one of these attains $1344^2$: the class of the primitive group $\AGL(3,2)$, of order $1344$, with normalizer of order $1344$.

(c) $H_m$ has index $2$ in $W_m$, so $W_m$ normalizes $H_m$, and by Lemma~\ref{lem:HK}(b) and \eqref{eq:binom},
\[
\frac{|H_m|\cdot|N_{S_n}(H_m)|}{n!}\ \ge\ \frac{2^{m-1}m!\cdot2^mm!}{(2m)!}=\frac{4^m}{2\binom{2m}{m}}\ \ge\ \frac12\sqrt{\frac{4(2m+1)}{3}}=\sqrt{\frac{n+1}{3}}.
\]
For even $n\ge14$ the upper bound is (a), since $\psi(n)=\sqrt{8(n+1)/5}$ for $n\ge13$. \qed

\begin{remark}\label{rem:wallis}
The number $u_b$ of Lemma~\ref{lem:wallis} equals $\prod_{j=1}^{b}\frac{(2j)^2}{(2j-1)(2j+1)}$, the $b$-th partial product of Wallis's formula for $\pi/2$, so $u_b$ increases to $\pi/2$. The computation in (c) therefore shows $|H_m|\cdot|N_{S_n}(H_m)|/(\sqrt n\,n!)\ge\frac12\sqrt{u_m(n+1)/n}\to\sqrt{\pi/8}$ as $n=2m\to\infty$. With (a): the upper limit, as $n\to\infty$, of the largest value of $|N|\cdot|N_{S_n}(N)|/(\sqrt n\,n!)$ over the subgroups $N\le S_n$ of minimal degree at least $4$ lies between $\sqrt{\pi/8}$ and $\sqrt{8/5}$.
\end{remark}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

Let $\psi_0(s)=1$ for $s\le3$ and $\psi_0(s)=\psi(s)$ for $s\ge4$. The smaller value for $s\le3$ is available because the only subgroup of $S_s$ of minimal degree at least $4$ is then the trivial group.

\begin{proposition}[groups with two invariant parts]\label{prop:split}
Let $G\le\Sym(\Omega)$ have minimal degree at least $4$, and let $\Omega=O\sqcup R$ with $O$ and $R$ nonempty and $G$-invariant, $|O|=a$, $|R|=b$. Then $|G|^2\le\psi_0(a)\,\psi_0(b)\,a!\,b!$.
\end{proposition}

\begin{proof}
Put $N_1=(G_{(R)})^{O}\le\Sym(O)$ and $N_2=(G_{(O)})^{R}\le\Sym(R)$. An element of $G_{(R)}$ has the same support as its restriction to $O$, so $\md(N_1)\ge4$, and $\md(N_2)\ge4$ for the same reason with $O$ and $R$ exchanged. The restriction $G\to G^{O}$ has kernel $G_{(O)}$, which restricts injectively to $R$, so $|G|=|G^{O}|\cdot|N_2|$; exchanging $O$ and $R$, $|G|=|G^{R}|\cdot|N_1|$. Since $G_{(R)}\trianglelefteq G$, the group $G^{O}$ normalizes $N_1$, and $G^{R}$ normalizes $N_2$. Therefore
\[
|G|^2=|N_1|\,|G^{O}|\cdot|N_2|\,|G^{R}|\le|N_1|\,|N_{\Sym(O)}(N_1)|\cdot|N_2|\,|N_{\Sym(R)}(N_2)|.
\]
For a set of $s\ge4$ points and a subgroup $N$ of its symmetric group with $\md(N)\ge4$, $|N|\cdot|N_{\Sym}(N)|\le\psi(s)\,s!$ by Corollary~\ref{cor:norm}(a); for $s\le3$ the only such subgroup is $N=1$, and $|N|\cdot|N_{\Sym}(N)|=s!$.
\end{proof}

With $\psi(2)=2$ in place of $\psi_0(2)=1$ the bound of Proposition~\ref{prop:split} would not suffice below: it would exceed $g(15)^2$ for $a=2$, $b=13$.

\begin{lemma}[comparisons with $g$]\label{lem:num}
\begin{enumerate}[(a)]
\item $\psi(13)\cdot13!<g(14)^2$.
\item For every $n\ge14$ and every $2\le a\le n/2$: $\ \psi_0(a)\,\psi_0(n-a)\,a!\,(n-a)!<g(n)^2$.
\item $M(n)<g(n)$ for every $14\le n\le60$, and $4^n<g(n)$ for every $n\ge61$.
\item For all $a\ge3$ and $b\ge2$ with $n=ab\ge14$: $\ (b!)^2\,(\psi(a)\,a!)^b<g(n)^2$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:num}. Parts (b) and (d) are checked by exact computations for $n\le400$ and proved by hand for $n\ge401$; the first half of (c) is read off the table of $M(n)$; the rest is proved by hand.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Lower bound.} By Lemma~\ref{lem:HK}(b), $H_m$ and $K_m$ have minimal degree at least $4$ and order $2^{m-1}m!=g(2m)=g(2m+1)$, in $S_{2m}$ and, fixing the point $2m+1$, in $S_{2m+1}$. So $f(n)\ge g(n)$ for $n\ge2$.

\emph{Upper bound.} We prove by induction on $n\ge14$ that every $G\le S_n$ with $\md(G)\ge4$ has $|G|\le g(n)$, and we record when equality can hold. Exactly one of the following five cases holds for $G$.

\emph{Case 1: $G$ fixes a point.} Then $G$ acts faithfully on the other $n-1$ points with minimal degree at least $4$, so $|G|\le f(n-1)$. For $n=14$, Corollary~\ref{cor:norm}(a) and Lemma~\ref{lem:num}(a) give $f(13)^2\le\psi(13)\cdot13!<g(14)^2$. For $n\ge15$ the induction hypothesis gives $f(n-1)=g(n-1)$, and $g(n-1)=g(n)$ if $n$ is odd, while $g(n-1)=g(n-2)<g(n)$ if $n$ is even. So $|G|\le g(n)$, with strict inequality if $n$ is even.

\emph{Case 2: $G$ is intransitive and fixes no point.} Let $O$ be an orbit of least size $a$; then $2\le a\le n/2$. By Proposition~\ref{prop:split} with $R$ the complement of $O$, and Lemma~\ref{lem:num}(b), $|G|^2\le\psi_0(a)\,\psi_0(n-a)\,a!\,(n-a)!<g(n)^2$.

\emph{Case 3: $G$ is primitive.} Since $G$ contains no $3$-cycle, it does not contain $A_n$. So $|G|\le M(n)<g(n)$ if $n\le60$, and $|G|\le4^n<g(n)$ if $n\ge61$, by Theorem~\ref{thm:PS} and Lemma~\ref{lem:num}(c).

\emph{Case 4: $G$ is transitive and has a block system $\cB$ with blocks of size $2$.} Then $n=2m$. Let $D$ be the kernel of the action of $G$ on $\cB$. It is a subgroup of the direct product of the $m$ groups of order $2$ that exchange the two points of one block; identify this product with $\mathbb F_2^m$. An element of $D$ with exactly one non-zero coordinate would be a transposition, so $D$ contains no vector of weight $1$; in particular $D$ is a proper subgroup of $\mathbb F_2^m$, so $|D|\le2^{m-1}$. Hence $|G|=|G^{\cB}|\cdot|D|\le m!\cdot2^{m-1}=g(n)$, where $G^{\cB}$ is the group induced on the $m$ blocks.

\emph{Case 5: $G$ is transitive and imprimitive, and has no block system with blocks of size $2$.} Take a block system with $b\ge2$ blocks of size $a\ge3$, $ab=n$, and let $D$ be the kernel of the action of $G$ on the blocks. By Lemma~\ref{lem:basic}, $(D,D,D)$ is a triple, and $D$ leaves every block invariant, so Lemma~\ref{lem:parts} and Theorem~\ref{thm:triple} in degree $a$ give $|D|^2\le(\psi(a)\,a!)^b$. Hence $|G|^2\le(b!)^2|D|^2\le(b!)^2(\psi(a)\,a!)^b<g(n)^2$ by Lemma~\ref{lem:num}(d).

This proves (a). Equality $|G|=g(n)$ can hold only in Case~4, and in Case~1 when $n$ is odd.

\emph{Proof of (b).} Let $n=2m\ge14$ and $|G|=g(n)$ with $\md(G)\ge4$. Then $G$ is in Case~4, $|D|=2^{m-1}$ and $G^{\cB}=\Sym(\cB)$. All partitions of $\{1,\dots,2m\}$ into pairs are conjugate under $S_{2m}$, so after conjugation $\cB$ is the partition into the pairs $\{2i-1,2i\}$, $G\le W_m$ with index $2$, and $D=G\cap B_m$. A subgroup of index $2$ in $\mathbb F_2^m$ is the kernel of a non-zero linear form $x\mapsto\sum_ic_ix_i$; it contains no unit vector if and only if every $c_i$ is $1$. So $D=E_m:=\{\beta\in B_m:|\beta|\text{ even}\}$. The map $\beta\hat\pi\mapsto(|\beta|\bmod2,\ \pi)$ is a surjective homomorphism $W_m\to\mathbb F_2\times S_m$ (its components are the character $\chi_1$ and the action $\beta\hat\pi\mapsto\pi$ on the pairs, from the proof of Lemma~\ref{lem:HK}) with kernel $E_m$. Hence the subgroups of index $2$ in $W_m$ that contain $E_m$ are the preimages of the subgroups of index $2$ in $\mathbb F_2\times S_m$, that is, the kernels of the three non-zero homomorphisms $\mathbb F_2\times S_m\to\mathbb F_2$, $(x,\pi)\mapsto ux+v\,\sigma(\pi)$ with $(u,v)\ne(0,0)$, where $\sigma(\pi)\in\mathbb F_2$ is the parity of $\pi$; here we use that $A_m$ is the only subgroup of index $2$ in $S_m$. For $(u,v)=(1,0)$ the preimage is $H_m$; for $(1,1)$ it is $K_m$; for $(0,1)$ it is $\{\beta\hat\pi:\pi\text{ even}\}$, which contains the transposition $t_1$. So $G$ is conjugate to $H_m$ or to $K_m$. Conversely both have minimal degree at least $4$ and order $g(n)$, and they are not conjugate, by Lemma~\ref{lem:HK}.

\emph{Proof of (c).} Let $n=2m+1\ge15$ and $|G|=g(n)$ with $\md(G)\ge4$. Then $G$ is in Case~1: it fixes a point, and on the remaining $2m\ge14$ points it is a group of minimal degree at least $4$ and order $g(n)=g(2m)$. By (b), $G$ is conjugate in $S_n$ to $H_m$ or to $K_m$, regarded as subgroups of $S_n$ fixing $n$. These two subgroups have minimal degree at least $4$ and order $g(n)$, and they are not conjugate in $S_n$ by Lemma~\ref{lem:HK}(c).
\end{proof}

\section{Open questions}\label{sec:open}

\begin{question}
For a fixed $d\ge5$, what is the largest order of a subgroup of $S_n$ of minimal degree at least $d$, for all sufficiently large $n$? Theorem~\ref{thm:triple} uses only $\md(K)\ge4$, so it gives the same bound on $|X|\,|Y|$ for every such $d$.
\end{question}

\begin{question}
What is the upper limit, as $n\to\infty$, of the largest value of $|N|\cdot|N_{S_n}(N)|/(\sqrt n\,n!)$ over the subgroups $N\le S_n$ of minimal degree at least $4$? By Remark~\ref{rem:wallis} it lies between $\sqrt{\pi/8}>0.626$ and $\sqrt{8/5}<1.265$.
\end{question}

\begin{question}
For even $n=2m\ge14$, let $g_2(n)$ be the largest order of a subgroup of $S_n$ of minimal degree at least $4$ that is not conjugate to $H_m$ or $K_m$. Subgroups of index $2$ in $H_m$ give $g_2(n)\ge g(n)/2$. In degree $16$ the wreath product $\AGL(3,2)\wr S_2$, imprimitive with two blocks of size $8$, has minimal degree $4$ and order $2\cdot1344^2=\frac7{10}\,g(16)$. What is $g_2(n)$? Is $g_2(n)=g(n)/2$ for all sufficiently large even $n$?
\end{question}

\appendix

\section{Proofs of Lemmas~\ref{lem:ineq} and~\ref{lem:num}}\label{app:ineq}

Throughout, $\alpha(n)=\sqrt{8(n+1)/5}$, so $\psi(n)=\alpha(n)$ for $n\in\{10,11\}$ and for every $n\ge13$.

\subsection*{Proof of Lemma~\ref{lem:ineq}}

\emph{(i).} The values in \eqref{eq:psi} are at least $1$, and $\alpha(n)\ge1$. The numbers $\psi(n)^2/n$ for $n=1,\dots,9$ and $n=12$ are
\[
1,\quad 2,\quad \tfrac34,\quad 9,\quad \tfrac{20}{9},\quad \tfrac{200}{3},\quad \tfrac{112}{25},\quad \tfrac{6272}{25},\quad \tfrac{441}{100},\quad \tfrac{1452}{49},
\]
and for the other $n$, $\psi(n)^2/n=\frac{8(n+1)}{5n}\le\frac{16}{5}$. The largest is $\frac{6272}{25}=c_0^2$, attained only at $n=8$. For the last claim, $\psi(n)^2\ge\frac{8(n+1)}{5}$ at $n=5,6,7,8,9,12$ reads $\frac{100}{9}\ge\frac{48}{5}$, $400\ge\frac{56}{5}$, $\frac{784}{25}\ge\frac{64}{5}$, $\frac{50176}{25}\ge\frac{72}{5}$, $\frac{3969}{100}\ge16$, $\frac{17424}{49}\ge\frac{104}{5}$.

\emph{(ii).} For $2\le s\le400$ the inequality is verified for each of the $79800$ pairs $(s,k)$ by exact rational arithmetic, after squaring both sides (see `Computations'). Let $s\ge401$. If $k=1$ or $k=s-1$, the left side is $\psi(1)\,\psi(s-1)=\alpha(s-1)\le\alpha(s)\le s\,\psi(s)$. If $2\le k\le s-2$, then by (i)
\[
\psi(k)\,\psi(s-k)\le c_0^2\sqrt{k(s-k)}\le c_0^2\,\frac s2\qquad\text{and}\qquad\binom sk\psi(s)\ge\binom s2\alpha(s)\ge\frac{s(s-1)}{2}\sqrt{\frac{8s}{5}},
\]
and $c_0^2<251<400\cdot25\le(s-1)\sqrt{8s/5}$.

\emph{(iii).} Put $Q(a,b)=\dfrac{(ab)!}{(a!)^b(b!)^2}$; the claim is $\psi(a)^b\le Q(a,b)\,\psi(ab)$. We have
\begin{equation}\label{eq:Q}
Q(a,2)=\frac14\binom{2a}{a}\qquad\text{and}\qquad\frac{Q(a,b+1)}{Q(a,b)}=\frac{1}{(b+1)^2}\binom{(b+1)a}{a}\ge(b+1)^{a-2},
\end{equation}
because $\binom{ca}{a}=\prod_{i=0}^{a-1}\frac{ca-i}{a-i}\ge c^a$ for every integer $c\ge1$.

\emph{$a=2$} (so $b\ge3$). The claim reads $4^b(b!)^2\le(2b)!\,\psi(2b)$, that is, $4^b/\binom{2b}{b}\le\psi(2b)$. By \eqref{eq:binom} the left side is less than $\alpha(2b)$, and $\alpha(2b)\le\psi(2b)$ by (i), as $2b\ge6$.

\emph{$a=3$.} Since $3!\cdot\psi(3)=9$ and $\psi(3b)\ge1$, it suffices that $(b!)^2\,9^b\le(3b)!$ for $b\ge2$. For $b=2$ this is $324\le720$, and from $b$ to $b+1$ the right side is multiplied by $(3b+1)(3b+2)(3b+3)$ and the left side by $9(b+1)^2$, and $(3b+1)(3b+2)(3b+3)=3(b+1)(3b+1)(3b+2)\ge9(b+1)^2$.

\emph{$a=4$.} Here $4!\cdot\psi(4)=144$. For $b=2$ the claim is $4\cdot144^2=82944\le8!\cdot\psi(8)$, true since $8!=40320$ and $\psi(8)>3$. For $b\ge3$ it suffices that $(b!)^2\,(4!\,\psi(4))^b\le(4b)!$: for $b=3$ this is $107495424\le479001600$, and from $b$ to $b+1$ the right side is multiplied by $(4b+1)(4b+2)(4b+3)(4b+4)$ and the left side by $144(b+1)^2$, and $(4b+1)(4b+2)\ge12(b+1)$ and $(4b+3)(4b+4)\ge12(b+1)$ for every $b\ge1$.

\emph{$a\ge5$.} Put $\tau(a)=\binom{a}{\lfloor a/2\rfloor}$. Then $\psi(a)\le\tau(a)$: for $a=5,6,7,8,9,12$ this reads $\frac{10}{3}\le10$, $20\le20$, $\frac{28}5\le35$, $\frac{224}{5}\le70$, $\frac{63}{10}\le126$, $\frac{132}{7}\le924$, and otherwise $\psi(a)=\alpha(a)\le a\le\tau(a)$. We show $\tau(a)^b\le4\,Q(a,b)$ by induction on $b\ge2$. For $b=2$, $\tau(a)^2\le\sum_i\binom ai^2=\binom{2a}{a}=4\,Q(a,2)$. For the step we use $\tau(a)\le3^{a-2}\le(b+1)^{a-2}$ and \eqref{eq:Q}; here $\tau(5)=10\le27$ and $\tau(a)\le2^a\le3^{a-2}$ for $a\ge6$. Finally $\psi(ab)\ge4$, because $ab\ge10$ and $\psi(12)=\frac{132}{7}$, $\alpha(n)\ge\alpha(10)=\sqrt{17.6}>4$ for $n\ge10$. So $\psi(a)^b\le\tau(a)^b\le4\,Q(a,b)\le\psi(ab)\,Q(a,b)$. \qed

\subsection*{Proof of Lemma~\ref{lem:num}}\label{app:num}

We first record a lower bound for $g$: for every $n\ge4$,
\begin{equation}\label{eq:g}
\frac{g(n)^2}{n!}>\frac{1}{2\sqrt{3n}}.
\end{equation}
For even $n=2m$, $g(n)^2/n!=4^{m-1}(m!)^2/(2m)!=4^m/\big(4\binom{2m}{m}\big)\ge\frac12\sqrt{(n+1)/3}$ by \eqref{eq:binom}, which is larger than $1/(2\sqrt{3n})$. For odd $n=2m+1\ge5$, $g(n)^2/n!=4^m/\big(4\binom{2m}{m}(2m+1)\big)=\sqrt{u_m}/(4\sqrt n)>\sqrt{4/3}/(4\sqrt n)$ by Lemma~\ref{lem:wallis}, as $m\ge2$.

\emph{(a).} $\psi(13)=\sqrt{112/5}<5$ and $13!=6227020800$, so $\psi(13)\cdot13!<3.2\cdot10^{10}$, while $g(14)^2=322560^2>10^{11}$.

\emph{(b).} For $14\le n\le400$ the inequality is verified for each of the $39571$ pairs $(n,a)$ by exact rational arithmetic, after squaring (see `Computations'); the largest value of the ratio of the two sides is less than $0.5666$, at $(n,a)=(15,2)$. Let $n\ge401$. By \eqref{eq:g} it suffices to show $\psi_0(a)\,\psi_0(n-a)\le\binom na\big/(2\sqrt{3n})$. If $a\in\{2,3\}$, then $\psi_0(a)=1$ and $\psi_0(n-a)=\alpha(n-a)\le\sqrt{8n/5}$, and $2\sqrt{3n}\cdot\sqrt{8n/5}=2\sqrt{24/5}\;n<5n\le\binom n2\le\binom na$. If $4\le a\le n/2$, then by Lemma~\ref{lem:ineq}(i), $\psi_0(a)\,\psi_0(n-a)\le c_0^2\sqrt{a(n-a)}\le c_0^2\,n/2$, and $\binom na\ge\binom n4$; so it suffices that $24\sqrt3\,c_0^2\le(n-1)(n-2)(n-3)/\sqrt n$. The left side is less than $10429$, and the right side is at least $(n/2)^3/\sqrt n=n^{5/2}/8>401^2\cdot20/8>4\cdot10^5$.

\emph{(c).} The first half is read off the table in Appendix~\ref{app:table}; the largest value of $M(n)/g(n)$ for $14\le n\le60$ is $\frac1{16}$, at $n=15$ and $n=16$. For the second half, $30!\ge2^{94}$, because the factors $16,\dots,30$ have product at least $16^{15}=2^{60}$, the factors $8,\dots,15$ at least $8^8=2^{24}$, the factors $4,\dots,7$ at least $4^4=2^8$, and $2\cdot3>2^2$. So $g(61)=2^{29}\cdot30!\ge2^{123}>4^{61}$ and $g(62)=2^{30}\cdot31!>2^{124}=4^{62}$. For $n\ge61$, $g(n+2)/g(n)=2(\lfloor n/2\rfloor+1)\ge62>16$, so $4^n<g(n)$ for every $n\ge61$ by induction in steps of $2$.

\emph{(d).} For $14\le n\le400$ the inequality is verified for each of the $1463$ pairs $(a,b)$ by exact rational arithmetic, after squaring (see `Computations'); the largest value of $b!\,(\psi(a)\,a!)^{b/2}/g(n)$ is $\frac7{10}$, at $(a,b)=(8,2)$. Let $n=ab\ge401$. With $Q$ as in \eqref{eq:Q}, $(b!)^2(\psi(a)\,a!)^b=n!\,\psi(a)^b/Q(a,b)$, so by \eqref{eq:g} it suffices to show that
\[
R(a,b):=\frac{Q(a,b)}{\psi(a)^b\cdot2\sqrt{3ab}}\ \ge\ 1.
\]
\emph{$R(a,b)$ is non-decreasing in $b\ge2$, for each $a\ge3$.} By \eqref{eq:Q}, $R(a,b+1)/R(a,b)\ge(b+1)^{a-2}\big/\big(\psi(a)\sqrt{(b+1)/b}\big)\ge3^{a-2}\big/\big(\psi(a)\sqrt{3/2}\big)$, and $\psi(a)\sqrt{3/2}\le3^{a-2}$: for $a=3,\dots,9$ the left side is less than $1.84$, $7.35$, $4.09$, $24.5$, $6.86$, $54.9$, $7.72$ and the right side is $3$, $9$, $27$, $81$, $243$, $729$, $2187$; for $a\ge10$, $\psi(a)\sqrt{3/2}\le c_0\sqrt{3a/2}<20\sqrt a\le3^{a-2}$.

\emph{Base points.} $R(a,b)\ge1$ is verified by exact rational arithmetic for each of the $870$ pairs with $a\ge3$, $b\ge2$ and $200<ab\le400$ (see `Computations').

\emph{Conclusion.} Let $ab\ge401$. If $a\le200$, put $b_0=\lfloor400/a\rfloor$. Then $b_0\ge2$, $200\le400-a<ab_0\le400$ and $b>b_0$, so $R(a,b)\ge R(a,b_0)\ge1$. If $a\ge201$, then $\psi(a)^2=\frac{8(a+1)}{5}$ and, by \eqref{eq:Q} and \eqref{eq:binom},
\[
R(a,b)\ \ge\ R(a,2)=\frac{\binom{2a}{a}}{4\,\psi(a)^2\cdot2\sqrt{6a}}=\frac{5\binom{2a}{a}}{64\,(a+1)\sqrt{6a}}\ \ge\ \frac{5\cdot4^a}{128\sqrt6\;a(a+1)}\ \ge\ 1 ,
\]
since $4^a\ge63\,a(a+1)$ for $a\ge6$. \qed

\section{\texorpdfstring{The numbers $M(n)$ for $5\le n\le60$}{The numbers M(n) for n from 5 to 60}}\label{app:table}

The table gives the largest order $M(n)$ of a primitive subgroup of $S_n$ not containing $A_n$, computed from the library of primitive groups of GAP~\cite{GAP,PrimGrp}; $M(n)=0$ means that every primitive group of degree $n$ in the library contains $A_n$. According to the manual of~\cite{PrimGrp}, the library contains, up to conjugacy in the symmetric group, all primitive permutation groups of degree less than $4096$, as calculated in~\cite{Ron05} and~\cite{CQR}.

\begin{center}\small
\begin{tabular}{rr|rr|rr|rr}
$n$ & $M(n)$ & $n$ & $M(n)$ & $n$ & $M(n)$ & $n$ & $M(n)$\\ \hline
5 & 20 & 19 & 342 & 33 & 163680 & 47 & 2162\\
6 & 120 & 20 & 6840 & 34 & 0 & 48 & 103776\\
7 & 168 & 21 & 120960 & 35 & 40320 & 49 & 50803200\\
8 & 1344 & 22 & 887040 & 36 & 1451520 & 50 & 252000\\
9 & 1512 & 23 & 10200960 & 37 & 1332 & 51 & 0\\
10 & 1440 & 24 & 244823040 & 38 & 50616 & 52 & 11232\\
11 & 7920 & 25 & 28800 & 39 & 0 & 53 & 2756\\
12 & 95040 & 26 & 31200 & 40 & 12130560 & 54 & 148824\\
13 & 5616 & 27 & 303264 & 41 & 1640 & 55 & 39916800\\
14 & 2184 & 28 & 1451520 & 42 & 68880 & 56 & 80640\\
15 & 20160 & 29 & 812 & 43 & 1806 & 57 & 5630688\\
16 & 322560 & 30 & 24360 & 44 & 79464 & 58 & 0\\
17 & 16320 & 31 & 9999360 & 45 & 3628800 & 59 & 3422\\
18 & 4896 & 32 & 319979520 & 46 & 0 & 60 & 205320\\
\end{tabular}
\end{center}

\section*{Computations}

Lemma~\ref{lem:prim} for $n\le60$, the equality case of Corollary~\ref{cor:norm}(b), Lemma~\ref{lem:ineq}(ii) for $s\le400$ and Lemma~\ref{lem:num}(b), (c), (d) for $n\le400$ rest on three computations; through these lemmas, so do Theorems~\ref{thm:main} and~\ref{thm:triple} and Corollary~\ref{cor:norm}. No other step of the proofs rests on a computation.

\emph{Primitive groups.} A GAP program runs through the primitive groups of each degree $5\le n\le60$ in the library and prints the largest order below $n!/2$; this is the table of Appendix~\ref{app:table}.

\emph{Degree $8$.} A GAP program lists the conjugacy classes of subgroups of $S_8$, keeps those of minimal degree at least $4$, and prints the classes $N$ with $|N|\cdot|N_{S_8}(N)|=1344^2$, with a test of conjugacy to the primitive group of degree $8$ and order $1344$ in the library (named \texttt{ASL(3, 2)} there; it is $\AGL(3,2)$, since every element of $\mathrm{GL}(3,2)$ has determinant $1$).

\emph{Inequalities.} A Python program reads the table of $M(n)$ and verifies Lemma~\ref{lem:prim} for $n\le60$, Lemma~\ref{lem:ineq}(ii) for $s\le400$, and Lemma~\ref{lem:num}(b), (c), (d) and the base points of (d) for $n\le400$. All numbers are integers or rationals; $\psi(n)$ enters only through $\psi(n)^2$, and every inequality is compared after squaring both sides. No floating-point number enters a decision. The program also repeats, as cross-checks that the proofs do not need, the upper bound of Lemma~\ref{lem:ineq}(i) with its equality case and Lemma~\ref{lem:ineq}(iii) for arguments up to $400$, the bounds $\frac43\le u_b<\frac85$ of Lemma~\ref{lem:wallis} for $b\le2000$, and \eqref{eq:g} in non-strict form for $2\le n\le400$.

Software: GAP~4.16.1 with the package PrimGrp~4.0.3, and Python~3.9.6 (standard library only). The two GAP programs ran for 35 and 92 seconds and the Python program for 90 seconds (wall-clock time on a laptop, including start-up). The three programs, their outputs, the SHA-256 checksums of the outputs and a file giving the command that reruns each computation are in the folder \texttt{anc/computations} of the source package of this version, also deposited at \url{https://doi.org/10.5281/zenodo.25766322}.

\section*{Status}

Version~1, December 2026. No machine-checked proof (in Lean or another proof assistant) accompanies this note. The proofs have not been refereed; the checks that were made are described in the AI use statement. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & No\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, programs) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. The question answered is Holt's. Anthropic's Claude models, through Claude Code, produced the results, proofs, programs and text: Claude Opus~5.5 found and proved the theorems, and Claude Fable~5.2 wrote this text and the programs in the form archived with it. Separate runs of Claude Opus~5.5 and Claude Sonnet~5.5 and the OpenAI model gpt-6.2-sol, run through the Codex command-line tool, checked the proofs as written in the author's working files and repeated the computations with programs of their own. The errors these checks found were corrected before this version. These checks are not peer review.

\end{document}